\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Solubility with almost all primes inverted},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Solubility with almost all primes inverted}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}

We construct a decidable ring of algebraic numbers in which
solubility is undecidable for a family of genus-three
curves with finite solution sets and smooth integral points
at every prime.
In the same ring one can list all solutions of Thue and
superelliptic equations in specified degree ranges.
We admit a quadratic extension for each distinct program
output and use rank bounds to invert all but an arbitrarily
sparse infinite set of rational primes.
The finite-solution reduction works in three and four
variables over every intermediate ring containing the
full ring of integers.
For a second family of degree nine, a single common
nonintegral element in two designated coordinate rings
makes every nonempty instance infinite.

\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

Can a fixed ring admit an algorithm listing every solution
of a large class of genus-three equations while mere existence
is undecidable for other genus-three equations with finite
solution sets? We construct such a ring by choosing both
the algebraic integers it contains and the rational primes
it inverts. One choice of equations works throughout the
interval of rings between those two decisions.

Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Mat}
settled the unrestricted problem over \(\Z\).
The preprint of Sun and Xie \cite[Theorem~1.1]{SX} treats
five unrestricted integers and also allows four variables
with a sign condition. Ganz \cite[\S5]{Ganz103} studies
the role of the coefficient field, including a binary
construction using a transcendental element.
The present domains consist of algebraic numbers.
Our conclusions leave the three- and four-variable
problems over \(\Z\) open.

Poonen \cite{Poonen03} proved undecidability over certain
subrings of \(\Q\) obtained by inverting a set of primes
of density one. In our construction the algebraic extension
carries the undecidability. Admitting denominators could
erase the distinction between different inputs or produce
infinitely many solutions on a previously finite instance.
We make the omitted primes as sparse as any prescribed
computable rate permits, while preserving the distinction
on every intermediate ring. In particular the parameters
we use have no rational solution in the largest ring.
The existence of decidable membership also requires control
of late quadratic extensions. In the setting of height
finiteness studied by Bombieri and Zannier \cite{BZ103},
we use a bound on inertia at a new prime to locate every
element of bounded height.

Write \(W_i(e)\) for the distinct nonnegative integers
printed by program \(i\) on input \(e\), and fix a computable
pairing \(n=\langle i,e\rangle\) of \(\mathbb N^2\) with
\(\mathbb N=\{0,1,\ldots\}\). For a field \(L\) of algebraic
numbers and a set \(S\) of rational primes write
\(R_*=\mathcal O_L[S^{-1}]\). An algorithm listing points must
terminate. Effective Northcott means that one can list the
elements of \(L\) up to any given rational bound on absolute
multiplicative height.

\begin{definition}\label{def:dense109}
Put \(c=(8\prod_{p\le10000}p)^2\), with the product over primes.
For \(a>1\) congruent to \(1\bmod c\), set
\[
 H(T)=T^2+3cT+c^2,\qquad P(T)=H(T)^2-c^4=\prod_{j=0}^3(T+jc).
\]
Starting with \(U_1=X_1\), define
\[
 f(u)=u^3+u,\qquad U_{j+1}=f(U_j)+X_{j+1}^4,\qquad
 T=a+cU_m^2.
\]
For \(m\ge1\), denote by \(Z_{a,m}(R)\) the zeros in \(R^{m+1}\) of
\begin{equation}\label{eq:dense109}
       Y^2+H(T)Y+c^4/4=0.
\end{equation}
Write \(C_a\) for the binary curve in \(U,Y\), so
\((2Y+H(T))^2=P(a+cU^2)\). Let \(V_{a,m}(R)\) be the
\(\F_2\)-span in \(\Q^\times/\Q^{\times2}\) of the classes
\([d]\) for which the coordinates of some zero generate
a quadratic field \(\Q(\sqrt d)\) over \(\Q\).
\end{definition}

\begin{definition}\label{def:list109}
For \(b\ge4\), let \(\mathcal D_b(L)\) consist of the following
equations with coefficients in \(L\).
\begin{enumerate}
\item \(G(x,y)=\lambda\) for a squarefree homogeneous binary
form of degree \(4\le d\le b\) and \(\lambda\ne0\).
\item \(y^d=g(x)\) with \(g\) squarefree of degree \(n\),
\(3\le d,n\le b\) and \(\max(d,n)\ge4\).
\end{enumerate}
\end{definition}

\newcommand{\denseclaim}{For any integer \(b\ge4\) and any
unbounded nondecreasing computable function
\(h:\mathbb N\to\mathbb N\), one can construct an infinite
totally real multiquadratic field \(L\) with decidable membership
and effective Northcott, a decidable set \(S\) of rational
primes of density one with infinite complement satisfying
\[
       \#\{p\le x:p\notin S\}=o(h(\lfloor x\rfloor)),
\]
and computable strictly increasing labels
\(a_n>1\), \(a_n\equiv1\bmod c(n+1)!\), with these properties.
We can arrange \(S\cap[2,10000]=\{5\}\) and, for each
\(p\in S\), a finite subfield of \(L\) in whose completions
above \(p\) the element \(-1\) is a square.
\begin{enumerate}
\item There is a uniform algorithm listing all \(R_*\)-points
of every equation in \(\mathcal D_b(L)\). Each list is finite.
\item For every ring \(\mathcal O_L\subseteq R\subseteq R_*\),
every \(n=\langle i,e\rangle\) and \(m\ge1\), put \(a=a_n\).
Then
\begin{align*}
 Z_{a,m}(R)=\varnothing &\iff W_i(e)=\varnothing,\\
 \#Z_{a,m}(R)<\infty &\iff \#W_i(e)<\infty,\\
 \dim V_{a,m}(R)&=\#W_i(e).
\end{align*}
These spaces are independent of \(R,m\) and form a direct
sum over \(n\). No point in \(Z_{a,m}(R_*)\) has all
coordinates rational.
\item The hypersurfaces are smooth and geometrically integral,
have no affine-line factor over \(\mathbb C\), and have real
points and a \(\Z_p\)-point with unit \(Y\)-derivative for
every prime \(p\). Their degrees are \(5\) for \(m=1\) and
\(1+16\cdot3^{m-2}\) for \(m\ge2\).
\end{enumerate}}

\newcommand{\sharpclaim}{Use the field, primes and labels of
Theorem~\ref{th:dense109}. For \(m\ge2\) replace \(U_m\) by
\(X_1^2+\cdots+X_m^2\) in \eqref{eq:dense109}, obtaining an
equation of degree nine. Give \(X_j\) the domain \(R_j\)
and \(Y\) the domain \(R_Y\), each an arbitrary ring between
\(\mathcal O_L\) and \(R_*\).
The emptiness and square-class conclusions of
Theorem~\ref{th:dense109}(ii) persist.
\begin{enumerate}
\item If \(R_j\cap R_k=\mathcal O_L\) whenever \(j\ne k\),
the finiteness equivalence of that theorem persists as well.
\item If one pair of these rings has a nonintegral element
in common, every nonempty instance has infinitely many
solutions, already with \(Y\in\mathcal O_L\).
\end{enumerate}
The pairwise condition refers only to the first \(m\) slots.}

The two operations in Figure~\ref{fig:dense109} require
different estimates. Unit equations \cite{GY36,Gyory88}
test each proposed operation. Levin's theorem on integral
points of bounded degree \cite{Levin109} guarantees that
the search for an admissible extension terminates.
The uniform Mordell--Lang bound of Gao, Ge and K\"uhne
\cite{GGK109}, together with a bound on ranks obtained
before the next extension is chosen, controls how often
a prime must be omitted.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 C_a(R(E,A)) \arrow[r,equal] \arrow[d,"U"'] &
 C_a(R(E,A')) \arrow[r,hook] \arrow[d,"U"] &
 C_a(R(K,A')) \arrow[d,"U"] \\
 R(E,A) \arrow[r,hook] & R(E,A') \arrow[r,equal] & R(E,A')
\end{tikzcd}
\caption{One round for a previously assigned binary curve.
Here \(R(E,A)=\mathcal O_E[A^{-1}]\).
Enlarging \(A\) to \(A'\) leaves the point set unchanged.
A quadratic extension \(K/E\) may add points on the requested
curve, but every new first coordinate belongs to the old
field. Curves selected for complete enumeration retain their
point sets at both steps.}
\label{fig:dense109}
\end{figure}

\begin{restated}{th:dense109}
\denseclaim
\end{restated}

For example, two distinct outputs yield two independent
classes, hence a compositum of degree \(2^2=4\).
A program printing one value on halting gives a binary
family with finitely many solutions per input and
undecidable existence. For three and four variables
the degrees are \(1+16=17\) and \(1+16\cdot3=49\).
The extra coordinates satisfy a succession of genus-three
equations from Definition~\ref{def:list109}. This makes
each lifting problem finite even when denominators are allowed.

There is a sharp alternative for the lower degree version.
It depends on which coordinates can use a common denominator.

\begin{restated}{th:sharp109}
\sharpclaim
\end{restated}

For instance \(3^2+4^2=5^2\) gives a rational rotation
\((3/5,4/5)\) when two slots invert five. When only one
slot can have a pole at a given prime, its square cannot
cancel against the remaining squares.

\section{Point lists and rank bounds}

\paragraph{Two operations on points.}
Suppose that \(E\) is a number field and \(A\) is a finite
set of rational primes. Write \(R(E,A)=\mathcal O_E[A^{-1}]\).
We will enlarge \(A\) or pass to a quadratic extension of \(E\).
At each step we must know exactly which points the operation
adds. The first lemma makes individual tests effective.

\begin{lemma}\label{lem:lists109}
Over \(R(E,A)\) one can list the points of \(v^2=P(T)\),
of \(C_a\), and of each curve in \(\mathcal D_b(E)\).
If \(E\) is totally real, one can compute \(B(E,A)\)
such that \(C_a(R(E,A))\) is empty for \(a>B(E,A)\).
\end{lemma}
\begin{proof}
We use the effective unit equation \cite{GY36,Gyory88}.
When working in an auxiliary number field enlarge the set of
places to include the archimedean places, the places over \(A\)
and any specified finite supports. Always test the candidates
back in the original ring.

First split a binary form \(G\) into linear factors.
Include the supports of the scalar factors, coefficients,
nonzero pairwise determinants and \(\lambda\). Each linear
factor at a solution is then a unit outside these places.
Write the third as \(\alpha L_1+\beta L_2=L_3\) with both
constants nonzero. The complementary units
\(\alpha L_1/L_3,\beta L_2/L_3\) give finitely many directions
\((x:y)\). For each, solve the degree \(d\) equation in the
scale. This argument also works for binary degree three.

For \(y^d=g(x)\), test \(y=0\) directly. In a splitting
field include the leading coefficient, roots and their
nonzero differences in the support. The nonzero factors
\(x-\alpha\) have disjoint supports elsewhere, so all their
orders there are divisible by \(d\). Their classes modulo
\(d\)-th powers lie in a computable finite set. Indeed the
ideal of each factor outside the chosen places is a \(d\)-th
power. For each ideal class killed by \(d\) take a representative
ideal and a generator of its \(d\)-th power. Multiply the
generators by representatives of the units modulo \(d\)-th
powers in the same ring of integers with denominators.
These computations use the class group and unit algorithms
for number fields.

Adjoin \(d\)-th roots of the representatives for two factors.
Writing \(x-\alpha_i=u_i^d\) gives
\(u_1^d-u_2^d=\alpha_2-\alpha_1\).
The \(u_i\) are integral outside the chosen places, so the
binary argument applies for \(d\ge3\). Recover \(x,y\) and
filter the list.

For \(v^2=P(T)\) use three factors instead, after testing
the roots of \(P\). Write \(u_j^2=T+jc\) for \(j=0,1,2\).
Each difference and sum for two distinct indices is a unit
off the enlarged set, by their product. Put
\(w=u_0-u_2\), \(r=(u_0-u_1)/w\). Both \(r,1-r\) are units.
For each listed \(r\) we have
\[
      (r^2-r)w^2=c(1-2r),\qquad 2wu_0=w^2-2c .
\]
This gives finitely many \(T\). On \(C_a\) recover \(U\)
from \(U^2=(T-a)/c\) and \(Y\) from \(2Y+H(T)=v\).
For totally real \(E\) choose \(B(E,A)\) larger than every
real conjugate of the listed \(T\)'s, since \(a+cU^2\ge a\).
\end{proof}

\begin{lemma}\label{lem:exception109}
Fix \(E,A\). For any one curve in \(\mathcal D_b(E)\) only
finitely many quadratic extensions \(K/E\) add a point
over \(R(K,A)\). For \(C_a\) only finitely many add a
point with \(U\notin E\).
\end{lemma}
\begin{proof}
The projective completion of \(C_a\) is hyperelliptic of
genus three. Indeed \(P(a+cU^2)\) has eight distinct roots.
For a Thue equation the projective closure is smooth by
Euler's identity and the simple roots at infinity.
Its genus is \((d-1)(d-2)/2\), and the canonical system
of plane forms of degree \(d-3\) embeds it.

For \(y^d=g(x)\) let \(r=\gcd(d,n)\).
The simple roots of \(g\) give total ramification, so the
curve is geometrically integral. There are \(r\) points at
infinity on its smooth completion, with pole orders
\(d/r,n/r\) for \(x,y\). These orders follow by extracting
a \(d\)-th root of the unit in the Laurent expansion of
\(g\) over the algebraic closure. The forms
\[
       \omega=dx/y^{d-1},\qquad x\omega,\qquad y\omega
\]
are regular at the finite branch points by taking \(y\) as
uniformiser. Their orders at infinity are respectively
\[
 \frac{dn-n-d-r}{r},\qquad
 \frac{dn-n-2d-r}{r},\qquad
 \frac{dn-2n-d-r}{r}.
\]
They are nonnegative. When one degree is three this follows
by checking the other degree four and five and then using
\(r\le3\). When both are at least four use \(r\le\min(d,n)\).
The forms are independent and their ratios recover the
function field. Thus the genus is at least three and the
canonical map is birational. In particular neither type of
curve in Definition~\ref{def:list109} is hyperelliptic.

Apply Levin's theorem \cite[Theorem~5.5]{Levin109} with
degree two and the nonempty divisor at infinity. For precision,
first pass to a fixed finite extension \(E'/E\) splitting that
divisor and enlarge the set of places by a fixed finite set.
Integrality of the affine coordinates gives integrality
relative to this boundary. Indeed the pole divisor of the
coordinates, with the maximum pole order at each point,
is the pullback of the line at infinity under the map to
the plane closure, and has the same support.
All but finitely many integral points of degree at most
two over \(E'\) map into \(\mathbf P^1(E')\) under some
function of degree at most two over \(E'\).
There is no degree-one function. For the hyperelliptic
curve every degree-two function differs from \(U\) by
a fractional linear transformation over \(E'\).
Two distinct pencils would give a birational image
of bidegree \((2,2)\) and genus at most one.
Consequently \(U\in E'\) in this case. There are only
finitely many quadratic subextensions of \(E'/E\).
For every other \(K\), \(K\cap E'=E\), and each exceptional
point new over \(E\) determines its own quadratic extension.
This proves both assertions.
\end{proof}

The preceding lemma supplies no stopping bound for searching
the exceptional fields. We only need to test one candidate
at a time. To control denominators we need a different kind
of bound, uniform in a field we have yet to choose.

\paragraph{An elementary sieve for the two parameters.}
Let \(\omega(N)\) count distinct prime factors of a nonzero
integer \(N\). The following crude constants allow the
construction to choose an interval of primes before it
chooses the next label or extension.

\begin{lemma}\label{lem:sieve109}
Let \(F(t)\in\Z[t]\) have degree \(1\le r\le32\) and
positive leading coefficient. Suppose that outside a given
set of \(s\) rational primes the polynomial has no root
modulo primes up to \(10000\), and at most \(r\) roots
modulo every larger prime. There are arbitrarily large
positive integers \(t\) with
\(\omega(F(t))\le s+6200r\). One can find them by search.
\end{lemma}
\begin{proof}
Put \(z=X^{1/6200}\). Among the primes to be sieved,
those not in the exceptional set and between \(10000\)
and \(z\), use the disjoint bands
\(z^{2^{-j-1}}<p\le z^{2^{-j}}\) for \(j\ge0\).
Write \(\rho(p)\) for the number of roots.
For a band with upper end \(Y\),
\[
 \sum_{p\le Y}\frac{\log p}p\le2\log Y,\qquad
 \sum_{\rm band}\frac{\rho(p)}p\le128,\qquad
 V_j=\prod_{\rm band}(1-\rho(p)/p)\ge e^{-129}.
\]
For the first inequality use \(\lfloor Y/p\rfloor\ge Y/(2p)\)
in \(\log(\lfloor Y\rfloor!)\). The other two follow from
\(p>\sqrt Y\) and \(\rho(p)/p\le32/10000\).

For \(1\le t\le X\) let \(k_j\) count primes in band \(j\)
dividing \(F(t)\). With \(l_j=768+2j\) put
\[
 U_j'=\sum_{a=0}^{l_j}(-1)^a\binom{k_j}a,\qquad
 D_j'=\binom{k_j}{l_j+1}.
\]
The indicator of \(k_j=0\) lies between \(U_j'-D_j'\)
and \(U_j'\). Telescoping the products gives a lower
weight for avoiding all primes,
\[
         \prod_j U_j'-\sum_j D_j'\prod_{i\ne j}U_i'.
\]
Only nonempty bands occur. In the independent model with
probabilities \(\rho(p)/p\), each \(U_j'\) has expectation
at least \(V_j\) and
\(\mathbb E D_j'\le128^{l_j+1}/(l_j+1)!\le2^{-l_j-1}\).
As \(\sum_{j\ge0}e^{129}2^{-769-2j}<1/2\), the expected
weight is at least \(\frac12\prod_j V_j\).

Expanding the weight gives squarefree divisibility tests
of coefficients of absolute value at most one. In the
correction terms only one band exceeds its truncation.
All moduli satisfy
\[
   q\le z^{\sum_{j\ge0}(769+2j)2^{-j}}=z^{1542}.
\]
The Chinese remainder theorem gives the independent main
term times \(X\) with total error at most
\(\sum_{q\le z^{1542}}\prod_{p\mid q}\rho(p)
 \le\sum_{q\le z^{1542}}q=O(z^{3084})\).
There are \(O(1+\log\log X)\) bands. Thus the main term
is at least \(X\) divided by a fixed power of \(\log X\)
for large \(X\), and dominates the error. Omit the finitely
many zeros of \(F\). Since \(|F(t)|\le C_F X^r<z^{6200r+1}\)
for sufficiently large \(X\), at most \(6200r\) prime
factors exceed \(z\). This proves the lemma.
\end{proof}

\paragraph{Ranks before the primes are chosen.}
For a number field \(M\) and a finite set \(B\) of rational
primes containing two, let \(v(M,B)\) be the dimension over
\(\F_2\) of the square classes in \(M^\times\) with even
orders away from \(B\). Denote this space by \(H(M,B)\).
If \(h_M\) is the ideal class number, the argument with
ideals in Lemma~\ref{lem:lists109} gives
\begin{equation}\label{eq:rank109}
  v(M,B)\le [M:\Q](1+\#B)+\lceil\log_2 h_M\rceil .
\end{equation}
Indeed the unit contribution is at most the sum of the
numbers of real and complex places and of places above \(B\).
The class group after localisation is a quotient of the
ordinary class group.

\begin{lemma}\label{lem:rank109}
Fix a number field \(E\) and finitely many curves of
\(\mathcal D_b(E)\). Given bounds for \(\omega(D)\) and
\(\omega(P(a))\), one can bound, before choosing \(a,D\),
the Mordell--Weil ranks over \(E(\sqrt D)\) of the Jacobians
of those curves and of \(C_a\).
Here \(D\) is a positive integer, possibly one.
\end{lemma}
\begin{proof}
If \(N/M\) is quadratic and unramified away from \(B\)
at finite places, the norm maps \(H(N,B)\) to \(H(M,B)\).
Every class in its kernel comes from \(H(M,B)\). Indeed
if \(N_{N/M}(u)=s^2\), write \(u/s=t/\sigma(t)\) by
Hilbert's Theorem~90, where \(\sigma\) generates the
Galois group. Then \(u=t^2s/N_{N/M}(t)\), and unramifiedness
ensures that the descending element has even orders outside
\(B\). Consequently
\[
                      v(N,B)\le2v(M,B).
\]
This simpler inequality suffices even when a proposed
quadratic step is trivial.

Let \(J\) be a Jacobian of dimension \(g\) with all its
two-torsion rational over \(N\) and good reduction off \(B\).
The Kummer injection sends \(J(N)/2J(N)\) into
\(H(N,B)^{2g}\). To see the support restriction, at a
place of good reduction of odd residue characteristic
the point extends by properness. Its inverse image under
multiplication by two is finite \'etale over the valuation
ring. Hence the Kummer class is unramified, which for
a square class means even order. This bounds the rank by
\(2g\,v(N,B)\) and also bounds the rank over every subfield
of definition.

For a fixed curve in \(\mathcal D_b(E)\), choose once a
computable finite extension \(M/E\) splitting its Jacobian's
two-torsion. For clarity, one may enumerate divisors over
finite extensions until \(2^{2g}\) distinct degree-zero
classes killed by two have been found over a common field.
Principality of a degree-zero divisor is tested by nonvanishing
of its Riemann--Roch space. These are finite function-field
computations on the smooth projective model, and the search
terminates since all geometric torsion classes have algebraic
divisor representatives. A finite set \(B_0\) containing two
and the bad primes can also be computed. For the Thue model
exclude the supports of denominators, \(\lambda\), the
discriminant and \(d\). For \(y^d=g(x)\) exclude the
denominators, leading coefficient, discriminant and \(d\).
After splitting the roots at the remaining places the branch
sections stay disjoint. At each finite branch the cover
has a local parameter given by a \(d\)-th root of a parameter
times a unit. At infinity the local equation, after inversion
of \(y\), is \(v^d=t^n\) up to a unit. After an unramified
base change the unit has a \(d\)-th root in the completed
local ring. Normalising gives \(r=\gcd(d,n)\) smooth branches
with \(t=s^{d/r}\), \(v=\zeta s^{n/r}\) for appropriate
roots of unity \(\zeta\). This gives good reduction of the
smooth model and hence of the Jacobian. Take
\(N=M(\sqrt D)\) and add the primes of \(D\) to \(B_0\).
The bound now follows from \eqref{eq:rank109} and one
quadratic step.

For the varying \(C_a\) take \(M=E\) and adjoin \(\sqrt D\)
and the four square roots of \(-(a+jc)/c\). This splits
all eight branch points, hence also the two-torsion.
Indeed differences of the ramification points supply
the even subsets of the eight points modulo complements.
To see their independence, a principal relation supported
on the ramification points has a defining function fixed
up to sign by the involution. In the invariant case the
orders are all even and in the anti-invariant case all odd,
by the equation of the double cover. Thus the classes
have dimension six as required. Away from \(6cP(a)\)
the branch points are distinct in odd characteristic,
giving good reduction. Take \(B\) to be the support of
\(6cP(a)D\). At most five doublings of \eqref{eq:rank109}
bound \(v(N,B)\). All bounds use only the prescribed
support sizes and fixed data.
\end{proof}

\begin{corollary}\label{cor:uniform109}
For the curves just considered over \(K=E(\sqrt D)\)
with rank bound \(r_0\), the number of \(K\)-points
on each smooth completion is at most
\(C_b^{1+r_0}\) for a constant depending only on \(b\).
\end{corollary}
\begin{proof}
If there is a point, use it to embed the curve into its
Jacobian. Its degree for the principal polarisation is the
genus by the Abel--Jacobi class formula. No translate
of a positive-dimensional abelian subvariety lies in
the image since the genus exceeds one. Apply
Gao, Ge and K\"uhne \cite[Theorem~\(1.1'\)]{GGK109} to
the group of \(K\)-points of the Jacobian. Only finitely
many genera occur, by the plane degree bound and genus
three for \(C_a\). Take the maximum of these constants.
\end{proof}

We will use \(k+2\) in place of \(C_b\) at round \(k\).
Even if the estimate fails at the first few rounds, every
decision on individual points will still be exact. Only
an asymptotic statement about the set of primes uses this
constant. We obtain no effective rate of convergence for the
density from this argument.

\section{Building the field and choosing denominators}

The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\paragraph{Adding a label or a quadratic field.}
Keep a finite totally real multiquadratic field \(E\), a finite
set \(A\) of inverted rational primes, a finite collection of
curves from \(\mathcal D_b(E)\) whose point lists we preserve,
and finitely many labels \(a\). Each label has a distinct
reserve prime \(r_a>1+4c\), unramified in \(E\), with
\[
 v_{r_a}(a)=1,\qquad r_a\nmid b'+jc
 \quad (b'\ne a\text{ another label},\ 0\le j\le3).
\]
Each preceding extension has its own prime \(p>1+4c\),
different from the reserves and from every other extension
prime. We maintain at every such prime
\begin{equation}\label{eq:nonsq109}
       \left(\frac{-(b'+jc)/c}{p}\right)=-1
                 \qquad (0\le j\le3)
\end{equation}
for \(b'=1\) and for every label other than the one served
by that extension. Whether any of these primes is inverted
is immaterial.

\begin{lemma}\label{lem:step109}
With \(A\) fixed one can perform each of the following operations.
\begin{enumerate}
\item Add the next label \(a_n\), satisfying the stated
congruence, larger than one and all previous labels,
with \(C_{a_n}(R(E,A))=\varnothing\) and
\(\omega(P(a_n))\le s_0+24800\), where
\(s_0=1+\omega(P(1))\).
\item For a chosen label \(a\), adjoin \(\sqrt D\) with
\(D=P(a+cw^8)\), \(w\) a positive integer,
\(\omega(D)\le198401\), and a new arbitrarily large prime
\(p\) split completely in \(E\) such that \(v_p(D)=1\).
This prime avoids every earlier radicand, and \(D\) avoids
every earlier extension prime and every reserve prime.
Only \(C_a\) can acquire points among the assigned curves
and the preserved collection over \(R(E(\sqrt D),A)\).
It acquires an integral point with \(U=w^4\).
At every new point on \(C_a\) the coordinate \(U\) belongs to \(E\).
For a prescribed finite set of primes \(q>10000\) we
can additionally make \(D\) a nonsquare unit modulo every \(q\).
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a new reserve \(r\) avoiding the old supports,
earlier shifted labels, ramification in \(E\), and
\(c(n+1)!\). Impose \(a_n\equiv r\bmod r^2\) and
\(a_n\equiv1\) modulo the product of \(c(n+1)!\), earlier
extension primes and earlier reserves. On this progression
the only possible fixed prime divisors of \(P(a_n)\)
divide \(rP(1)\). In particular no prime up to \(10000\)
divides it, and every prime outside that support either has
no roots or at most four. Lemma~\ref{lem:sieve109} lets
us impose the support bound and exceed \(B(E,A)\) in
Lemma~\ref{lem:lists109}. This proves (i), including
\eqref{eq:nonsq109} by its condition for \(b'=1\).

For (ii), adjoin to \(E\) the square roots of the numbers
in \eqref{eq:nonsq109} for \(b'=1\) and all labels other
than \(a\), and call the field \(M\). It contains
\(\sqrt{-1}\) since \(c\) is a square. Complex conjugation
fixes \(E\) and changes the sign of every indicated root.
The prime \(r_a\) stays unramified in \(M\), so the odd
order of \(-a/c\) there allows us to extend this automorphism
to \(M(\sqrt{-a/c})\) fixing the last root. Chebotarev
\cite{Cheb51} in this multiquadratic extension gives
arbitrarily large \(p\) with this Frobenius. Exclude all
the specified supports as well as those of \(ac\) and the prescribed primes \(q\).
Then \(p\equiv3\bmod4\), and \(-a/c\) is a nonzero eighth
power modulo \(p\), since the group of squares has odd order.

Choose \(w\bmod p^2\) with \(v_p(a+cw^8)=1\) by the
nonzero derivative \(8cw^7\bmod p\). The other three
factors are units. For each reserve and earlier extension
prime avoid the at most 32 roots of \(P(a+cw^8)\).
At each prescribed \(q\), including any such reserve or
earlier extension prime, choose the residue to give a
nonsquare unit. The polynomial \(P(a+cw^8)\) has degree
32 and at least 24 simple geometric roots modulo \(q\),
because at most one factor has a multiple root. The character
bound \cite[Theorem~5.41]{LN} gives at least
\((q-32-31\sqrt q)/2>0\) such residues. This choice
automatically satisfies the avoidance just required.
Combine these congruences. All primes dividing \(c\)
are automatically avoided. On the resulting progression
the sieve lemma applies with \(r=32\) and a single exceptional
prime \(p\). It supplies the required \(w\).
The field \(K=E(\sqrt D)\) is totally real, ramified above
\(p\) and unramified above all reserves.

List the points over \(R(K,A)\) on all the curves in the
two finite collections by Lemma~\ref{lem:lists109}.
Reject \(K\) if a preserved curve acquires a point or any
assigned \(C_{b'}\) has a point with \(U\notin E\).
On repetition take \(p\) larger and avoiding all rejected
radicands as well. The fields are distinct by ramification,
so Lemma~\ref{lem:exception109} proves termination.

For \(b'\ne a\) consider a point on \(C_{b'}\) in the accepted
field. At each place of \(E\) over \(p\), with normalised
order \(v\), we have
\begin{equation}\label{eq:pole109}
 v(P(b'+cU^2))=
 \begin{cases}
 0 & v(U)\ge0,\\
 8v(U) & v(U)<0 .
 \end{cases}
\end{equation}
The first line uses splitting and \eqref{eq:nonsq109}.
The second holds because the pole dominates all four
factors. If \(2Y+H(b'+cU^2)\) were outside \(E\), its
square would equal \(D\) times a nonzero square in \(E\)
and would have odd order. Thus \(Y\in E\) as well.
Here \(R(K,A)\cap E=R(E,A)\), since restriction multiplies
each normalised order by a positive ramification index.
Finally \(U=w^4\) and \(Y=(\sqrt D-H(a+cw^8))/2\)
give a new point, integral by the monic equation.
\end{proof}

\begin{theorem}\label{th:dense109}
\denseclaim
\end{theorem}
\begin{proof}
We first give the construction, then prove the estimate
for omitted primes and identify the points of every equation.

\emph{Order of the operations.}
Start with \(E=\Q\), \(A=\{5\}\), no labels and no
preserved curves. Put \(x_{-1}=10000\), omitting the other
primes up to this bound. At the start of round
\(k\ge0\), all primes up to \(x_{k-1}\) have received final
decisions. Plan to add one label \(a_k\), at most one
quadratic extension, and at most one equation of
\(\mathcal D_b(E)\) to the preserved list.
Choose the equation now. For example, use a fixed coding
of algebraic numbers and select the least as yet untreated
valid code up to \(k\) whose coefficients are in \(E\),
if there is one. Every equation over the eventual union
will be selected, since any finite tuple of its coefficients
enters a finite field layer.

Let \(t_k\) bound the total number of curves after these
additions. Before enlarging \(A\), use
Lemmas~\ref{lem:rank109} and~\ref{lem:step109} to compute a
rank bound \(r_k\) for all these curves over the field at
the end of the round. Use the support bounds for the
unselected label and radicand, including the choice \(D=1\)
if there is no extension. Define
\[
       B_k=1+t_k(k+2)^{1+r_k},\qquad
       h_0(x)=\min(h(x),\lfloor\sqrt x\rfloor).
\]
Choose an integer \(x_k>x_{k-1}\) so the new interval
contains at least one prime and
\begin{equation}\label{eq:block109}
           h_0(x_k)\ge(k+1)\Big(1+\sum_{j=0}^k B_j\Big).
\end{equation}
This terminates because \(h_0\) is unbounded. No estimate
for \(C_b\) enters this choice.

Omit the first prime of \((x_{k-1},x_k]\). For each remaining
prime \(p\) in increasing order, test whether adjoining
\(1/p\) to \(R(E,A)\) adds any point on any previously
assigned \(C_a\) or previously preserved curve. Compare
the finite lists of Lemma~\ref{lem:lists109}. If it adds a
point omit the prime forever. Otherwise add \(p\) to \(A\).
Throughout this interval the field and both lists of
curves stay fixed.

Now preserve the chosen equation, recording its current
finite list. Add \(a_k\) by Lemma~\ref{lem:step109}(i).
Simulate the programs with \(n=\langle i,e\rangle\le k\)
on their respective inputs for \(k\) steps. Append each
newly observed pair \((n,w')\) of index and printed value
to a queue, once only, breaking ties in lexicographic order.
If the queue is nonempty, remove its first pair and perform
operation (ii) for \(a_n\). At extension number \(\ell\),
starting at zero, require \(p_\ell>2^\ell\).
Use the extra prescription in Lemma~\ref{lem:step109}
for every \(q\in A\) with \(q>10000\) and \(q\equiv3\bmod4\).
The integer \(w\) chosen by the operation need not equal
the printed value \(w'\). Every request is eventually served
because only finitely many requests precede it.

\emph{The ring and the omitted primes.}
Let \(S\) and \(L\) be the unions of the sets \(A\) and
fields \(E\). Each round terminates. Thus \(S\) is decidable,
and omitting one prime per interval makes its complement
infinite. There are infinitely many extensions, since the
programs include infinite enumerations. Write \(D_\ell\)
for their radicands. The valuation at \(p_\ell\) is one on
\(D_\ell\) and zero on every other \(D_j\).
Each extension doubles the degree.
For \(q\in S\) congruent to three modulo four, the next
extension after its admission includes a square root of
a nonsquare unit \(D\) modulo \(q\).
Then \(-1/D\) is a square in \(\Q_q\), so \(-1\) is a
square at every place over \(q\) in \(\Q(\sqrt D)\).
For \(q\equiv1\bmod4\) this holds already in \(\Q_q\). Lemma~\ref{lem:inertia103c},
with stages indexed by the extensions, gives decidable
membership and effective Northcott. Membership in \(R_*\)
is decidable by testing the finitely many denominator
primes in the field generated by the element. The orders
are multiplied by positive ramification indices upon
extension, so the test is independent of the finite layer.

In interval \((x_k,x_{k+1}]\) each omission after the first
uses a different point in the field at the end of round \(k\).
Indeed such a point needs the omitted prime in its denominator
and can never occur in a later test for a single different
prime. By Corollary~\ref{cor:uniform109} the number of omissions
in that interval is at most \(B_k\) as soon as \(k+2\ge C_b\).
Thus for \(x_k\le x\le x_{k+1}\) the number of omitted
primes up to \(x\) is bounded by a fixed finite constant
plus \(\sum_{j\le k} B_j\). Equation~\eqref{eq:block109}
gives \(o(h_0(\lfloor x\rfloor))\). The prime number theorem
then gives density one relative to the primes.

Once an equation in \(\mathcal D_b(L)\) is selected, neither
operation ever changes its list of points. Every \(R_*\)-tuple
occurs at a finite stage, because its field and set of
denominator primes are finite. Simulating to selection
therefore computes the entire list. This proves (i).

\emph{Solutions and their fields.}
At assignment the binary curve is empty over the current
ring. Subsequent denominators cannot add a point.
An extension adds points only for the requested label,
adds at least one integral point there, and adds only
finitely many by Lemma~\ref{lem:lists109}.
In particular there is no rational point of this curve
in \(R_*^2\). Indeed at its first appearance after assignment
such a point would have to be new in a field extension
with the denominator set held fixed, which is impossible
for rational coordinates. This reasoning also excludes
rational points whose denominators are admitted long after
assignment.

The prescribed points with \(U=w^4\) lift to ordinary integers
in the first \(m\) slots. Take \(X_1=w^4\) for \(m=1\), and
\(X_m=w\) with all earlier entries zero otherwise.
Conversely each \(U\in L\) admits only finitely many lifts
over \(R_*\) for each fixed \(m\). At one step the equation is
\[
                      x^4=U-u^3-u .
\]
The two critical values of \(u^3+u\) are
\(\pm2i/(3\sqrt3)\), outside the totally real field \(L\).
Thus the cubic is squarefree. This equation belongs to
\(\mathcal D_4(L)\), so part (i) gives a finite list.
Iterating gives the assertion, with an algorithm.
The integral lifts and this finite upper bound prove both
equivalences in (ii) for every intermediate ring.

More precisely, let \(I_n\) consist of the extension indices
serving \(n\). Then
\begin{equation}\label{eq:basis109}
            V_{a_n,m}(R)=\bigoplus_{\ell\in I_n}
                               \F_2[D_\ell].
\end{equation}
The integral lifts give the inclusion from right to left,
and the primes \(p_\ell\) prove independence. For the reverse
inclusion take a tuple generating a quadratic field \(H_0\).
Its projection to \(C_{a_n}\) generates \(H_0\) as well, by
the absence of rational projections. At the first appearance
of this projection after assignment it is new in an extension
with previous field \(E\). In particular \(H_0\not\subset E\)
since the denominator set is unchanged. By
Lemma~\ref{lem:step109}, \(U\in E\cap H_0=\Q\).
Thus \(H_0=\Q(\sqrt{P(a_n+cU^2)})\).
Every quadratic subfield of a multiquadratic layer comes from
a product of its generating classes by the sign characters.
For each \(j\notin I_n\), \eqref{eq:nonsq109} holds for \(a_n\)
at \(p_j\), even if \(a_n\) was assigned later.
Equation~\eqref{eq:pole109} over \(\Q\) excludes the factor
\([D_j]\) from this product. This proves \eqref{eq:basis109}
and the direct sum over \(n\).

\emph{Geometry and local points.}
Over \(\mathbb C\), every critical value of \(U_m\) is obtained
by iterating \(f\) one or more times on \(\pm i/\sqrt3\).
Indeed vanishing of the gradient forces the last variable
to be zero and either \(f'(U_{m-1})=0\) or the preceding
gradient to vanish. The square of every such value lies
in \(\Z[1/3]\), since \(f(z)^2=z^2(1+z^2)^2\).
It follows that \(a+cU_m^2\) cannot equal \(-jc\) at a
critical point, by reduction modulo two. At any zero with
\(2Y+H(T)=0\) we have \(P(T)=0\), \(U_m\ne0\), and \(P'(T)\ne0\).
Differentiating the completed square proves smoothness.

For geometric integrality start from the geometrically
integral double cover \(C_a\). In the polynomial ring
over an algebraic closure of its function field, the
polynomial \(U-f(U_{m-1})\) is not a square. Specialise all
variables except \(X_1\) to zero, giving
\(U-f^{\circ(m-1)}(X_1)\), of odd degree.
Therefore the binomial \(X_m^4-(U-f(U_{m-1}))\) for \(m\ge2\)
is irreducible over the fraction field, which contains the
fourth roots of unity. The equation is monic in \(X_m\),
so localisation to the generic base loses no component.
This proves geometric integrality. The degree of \(U_2\)
is four, and each further step triples it. The mixed term
in \eqref{eq:dense109} gives the claimed degrees.

In fact every morphism from \(\mathbb A^1_{\mathbb C}\)
to the hypersurface is constant. Its projection to the
genus-three curve is constant by Riemann--Hurwitz.
For every complex value \(\lambda\), the curve
\(x^4=\lambda-u^3-u\) is integral because the cubic has a
simple root. Its smooth completion has genus three in
the squarefree case. At a critical value the cubic has
one double and one simple root. The degree-four projection
to \(u\) has ramification contributions \(2,3,3\) at the
double root, simple root and infinity, giving genus one.
Any nonconstant map from the line would lift to the
normalisation and extend to the projective line, again
impossible. Descending the recursion forces all coordinates
constant. In particular no product with an affine line occurs.

Real points exist by positivity. At \(p\le10000\) the
equation reduces to \(Y(Y+1)=0\), so lift \(Y=0\).
At \(p>10000\) the four factors of \(P(a+cw^8)\) have
disjoint roots and at most one factor has a multiple root.
There are at least 24 simple geometric roots.
The quadratic character bound \cite[Theorem~5.41]{LN}
gives at least \((p-32-31\sqrt p)/2>0\) arguments giving
a nonzero square. Use \(U=w^4\) with the prescribed lifts
and apply Hensel's lemma in \(Y\), proving (iii).
\end{proof}

\begin{example}\label{ex:two109}
Suppose a program prints \(4,9,4\) and stops. If the two
requests are served at \(j,\ell\), the valuation matrix
of \(D_j,D_\ell\) at \(p_j,p_\ell\) is the identity.
Thus the dimension is two and the compositum of the quadratic
point fields has degree \(2^2=4\). For \(m=3\) write
\(u=X_1^3+X_1+X_2^4\). Substituting \((0,0,w)\) gives
\(u=0,\ U_3=w^4,\ T=a+cw^8\), so the two choices
\[
          Y=\frac{-H(a+cw^8)\pm\sqrt{D_j}}2
\]
at the first request have sum \(-H(T)\) and product
\((H(T)^2-D_j)/4=c^4/4\). The second request gives a
different pair. The repeated value contributes no new
extension. The degree in the four variables is
\(1+4\cdot3\cdot4=49\). The calculation counts independent
fields and supplies four points, without bounding the
number of other points by four.
\end{example}

\begin{corollary}\label{cor:complex109}
For each fixed \(m\ge1\), solubility on the constructed
sequence is many-one complete among computably enumerable
sets, even on a computable subsequence with only finitely
many solutions per input and at most one quadratic point
field. Infinitude on another computable family is
\(\Pi^0_2\)-complete and finiteness is \(\Sigma^0_2\)-complete.
The assertions hold simultaneously over all the intermediate
rings in Theorem~\ref{th:dense109}, even when counting only
points generating a quadratic field.
\end{corollary}
\begin{proof}
For the first reduction print zero once if a universal
simulation halts. A single nonzero line in the space of
square classes over \(\F_2\) contains just one nonzero
class. For the second, print \(r\) when an indexed program
has halted on all of \(0,\ldots,r\). Infinitely many outputs
are equivalent to totality. Conversely the three predicates
are respectively nonemptiness, infinitude and finiteness
of the computably enumerable output set, by the theorem
and its explicit quadratic lifts. This argument needs
no membership test for an intermediate ring.
\end{proof}

The comparison with part (i) is already visible in genus
three. For example, all solutions of \(x^4+y^4=\lambda\)
for \(\lambda\ne0\) and of \(y^4=x^3+x+\lambda\) for
\(\lambda\in L\) can be listed over \(R_*\). For a decidable
intermediate ring, filter these lists by membership.
The hard binary family also has genus three, with a
degree-two projection. Its labels are selected computably.
We do not obtain an integer-polynomial substitution for
this selection, or a reduction over the ordinary integers.

\section{When denominators can be shared}

The recursion in Definition~\ref{def:dense109} protects
finiteness over a common ring. For a sum of squares, the
answer depends on pairwise intersections of coordinate
rings, even when no coordinate ring is specified by a set
of rational primes.

\begin{lemma}\label{lem:subring109}
Let \(F\) be a number field and \(t\in F\) have a pole at
a finite place \(v\). Then \(\mathcal O_F[t]\) contains
every element of \(F\) integral at all finite places
other than \(v\).
\end{lemma}
\begin{proof}
For \(k\ge1\) the fractional ideal
\(\mathcal O_F+t^k\mathcal O_F\) has order
\(\min(0,k\,w(t))\) at every finite place \(w\).
A fixed element as in the statement belongs to this ideal
for large \(k\), by the valuation criterion for fractional
ideal membership.
\end{proof}

\begin{theorem}\label{th:sharp109}
\sharpclaim
\end{theorem}
\begin{proof}
A point still projects to the binary curve over \(R_*\).
Conversely a request produces \(U=w^4\), realised by
placing \(w^2\) in any one slot and zero elsewhere.
The emptiness assertion follows, and the same projections
and integral lifts prove \eqref{eq:basis109} without change.
In particular no rational projection occurs.

Assume the intersection condition. Fix a value \(U\) of
the projection, and choose an ordinary integer \(D>0\)
such that \(DU\in\mathcal O_L\). Consider a lift in
a number field \(F\subset L\) containing all its entries.
At any finite place \(v\) at most one \(X_j\) can have
a pole. Indeed if two had poles, Lemma~\ref{lem:subring109}
would put every element integral away from \(v\) in both
rings. The inverse of a generator of a positive principal
power of the corresponding prime ideal is such a nonintegral
element. This contradicts the intersection condition.

If \(v(X_j)<0\), then \(v(U)=2v(X_j)\) because every
other term is integral there. Hence every \(DX_j\)
is integral. At each archimedean embedding the absolute
value of \(X_j\) is at most the square root of the largest
absolute conjugate of \(U\), by total reality. Thus the
integral elements \(DX_j\) have bounded height independently
of \(F\). Effective Northcott gives a finite candidate list,
which can be filtered when the \(R_j\) are decidable.
This proves (i) by the integral lifts and the finiteness
of the binary point set for a finite output set.

For (ii) suppose, after renumbering, that \(t\in R_1\cap R_2\)
has a pole over \(p\). Necessarily \(p\in S\).
By Theorem~\ref{th:dense109} choose a finite subfield
\(F\subset L\) containing \(t\) and the indicated field
for \(p\). Choose a place \(v\mid p\) with \(v(t)<0\).
Since \(F\) is totally real, \(M=F(i)\), \(i^2=-1\), is
quadratic. The prime \(v\) splits in \(M\), because
\(-1\) is a square in \(F_v\).

Choose a prime \(\mathfrak q\) over \(v\) and a generator
\(\alpha\) of a positive principal power of \(\mathfrak q\).
For the nontrivial automorphism \(\sigma\) of \(M/F\),
the element \(\epsilon=\alpha/\sigma(\alpha)\) has norm
one, has infinite order and is a unit away from the two
primes above \(v\). For infinitely many positive integers
\(n\) we can write
\[
 \epsilon^n=u_n+i v_n,\qquad
 u_n^2+v_n^2=1,\qquad u_n,v_n\in R_1\cap R_2 .
\]
Indeed \(p\ne2\), so \(\epsilon\) is a unit at every dyadic
place. Take \(n\) divisible by its orders modulo two at
all these places. Both \(\epsilon^n\) and \(\epsilon^{-n}\)
are then congruent to one modulo two there. Consequently
\[
        u_n=(\epsilon^n+\epsilon^{-n})/2,\qquad
        v_n=(\epsilon^n-\epsilon^{-n})/(2i)
\]
belong to \(F\) and are integral away from \(v\).
Apply Lemma~\ref{lem:subring109} to \(t\).
For one request take its \(w\) and either integral \(Y\).
The coordinates \(w^2(u_n,v_n,0,\ldots,0)\) give infinitely
many distinct lifts, since their sum of squares is \(w^4\)
and \(\epsilon\) has infinite order.
\end{proof}

\begin{example}\label{ex:sharp109}
For \(R_j=\mathcal O_L[S_j^{-1}]\), \(S_j\subseteq S\),
the condition is exactly that the \(S_j\) be pairwise
disjoint. Take \(S_1=S\) and all other \(S_j=\varnothing\).
Degree nine then suffices in every higher arity for the
finite-solution reduction. One may even restrict all the
first \(m\) coordinates to \(\Z\) and allow for \(Y\)
only algebraic integers of degree at most two in \(L\).
The same integral lifts give the lower bound.

In contrast if \(5\in S_1\cap S_2\) take
\((u,v)=(3/5,4/5)\). Squaring \(u+iv\) gives
\((-7+24i)/25\), and \((-7)^2+24^2=625\).
Successive powers are distinct by their nonzero order
at one Gaussian prime above five. More generally when
all slots use the same ring, every proper enlargement of
\(\mathcal O_L\) within \(R_*\) makes every nonempty
degree-nine instance infinite.
\end{example}

\begin{corollary}\label{cor:overlap109}
For one fixed degree-nine equation in three variables
with at least one solution, infinitude is undecidable
as a function of a uniformly decidable sequence of rings
in just the second slot. That slot need invert at most
one rational prime.
\end{corollary}
\begin{proof}
Fix a program printing one value and use its label.
Take \(R_1=R_*\) and \(R_Y=\mathcal O_L\). Index the
primes of the decidable infinite set \(S\) in increasing
order from zero. For input \(e\) include prime number
\(k\) of this list in \(S_2(e)\) exactly if a universal
simulation on \(e\) first halts at step \(k\). For any
given prime this is a bounded test. Ring membership is
therefore uniformly decidable from the finitely many
denominator primes. Apply Theorem~\ref{th:sharp109} with
\(R_2=\mathcal O_L[S_2(e)^{-1}]\). Infinitude is equivalent
to halting, while nonemptiness is constant.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}